\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{133E55}
\definecolor{link}{HTML}{125975}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
  pdftitle={Doro's conjecture on the commutant of a Moufang loop}]{hyperref}
\newcommand{\F}{\mathbb F_3}
\DeclareMathOperator{\Nuc}{Nuc}
\DeclareMathOperator{\Mlt}{Mlt}
\newcommand{\topic}[1]{\par\addvspace{8pt}\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\sect}[2]{\markboth{#2}{}\par\noindent{\large\bfseries\color{ink}#1\quad #2}\par\nobreak\smallskip\noindent\ignorespaces}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{#1}}
\newtheorem{lemma}{Lemma}
\newtheorem*{theorema}{Theorem A}
\newtheorem*{theoremb}{Theorem B}
\title{Doro's conjecture on the commutant of a Moufang loop}
\author{Ronald de Man}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
\noindent
We disprove Doro’s conjecture by constructing a countably infinite, locally
finite Moufang loop of exponent three with trivial nucleus and nonnormal
commutant. On the other hand, we prove that the commutant of a Moufang
loop whose largest quotient of exponent dividing three is finite is
contained in a finite term of its upper central series. In particular,
every finitely generated Moufang loop with trivial center has trivial
commutant.
\end{abstract}
\vspace{2mm}
\sect{1}{Introduction}
For a Moufang loop $Q$, write
\[
  C(Q):=\{c:cx=xc\ \text{for all }x\in Q\},\qquad
  \Nuc(Q):=\{n:(nx)y=n(xy)\ \text{for all }x,y\in Q\}
\]
for the \emph{commutant} and the \emph{nucleus} of $Q$. For
Moufang loops, the three nuclei coincide.
Let $Z(Q):=C(Q)\cap\Nuc(Q)$ denote the \emph{center} of $Q$.
Doro's conjecture \cite{D}, in the formulation of Grishkov and
Zavarnitsine \cite[preprint, pp.~1--2]{GZ},
asserts that
\[
                    \Nuc(Q)=1\quad\Longrightarrow\quad C(Q)\unlhd Q.
\]
The following results show that a counterexample exists and that every
counterexample requires infinitely many generators.

\begin{theorema}
There is a countably infinite, locally finite Moufang loop $Q$ of exponent
three with trivial nucleus and nonnormal commutant.
\end{theorema}

\begin{theoremb}
Let $Q$ be a Moufang loop whose largest quotient of exponent dividing three
is finite. Then $C(Q)\subseteq Z_n(Q)$ for some finite $n$, where $Z_n(Q)$
is the $n$th term of the upper central series. In particular,
\[
                     Z(Q)=1\quad\Longrightarrow\quad C(Q)=1.
\]
This holds for every finitely generated Moufang loop, including every finite one.
\end{theoremb}

\noindent
Cs\"org\H{o} \cite{C} proved that for a finite Moufang loop with trivial nucleus,
normality of the commutant is equivalent to its triviality. Theorem~B proves
triviality of the commutant under the weaker assumption of trivial center.

\topic{Use of artificial intelligence}
All mathematical results and proofs presented in this paper were developed
by OpenAI’s GPT-6.3 Astra in response to prompts from the author. The model
also wrote the manuscript, which was subsequently lightly edited by the
author, and produced a formalization of the results in Lean, which was
successfully verified by Lean’s proof checker. The author takes full
responsibility for the contents of this paper.

\bigskip
\sect{2}{The exterior algebra construction}
While Grishkov and Zavarnitsine \cite{GZ} constructed Moufang loops with
nonnormal commutant, our construction uses an infinite-dimensional exterior
algebra to achieve the additional requirement of a trivial nucleus.
Let $V$ have basis $a,e_1,e_2,\ldots$ over $\F$ and let $E=\Lambda_{\F}V$
be its unital exterior algebra. Products in $E$ are written by juxtaposition.
For $x\in V$ define
\[
                 A_x:=1+x(1+a),\qquad B_x:=1+x(1-a).
\]
On $Q=V\oplus E$, with $X=(x,u)$ and $Y=(y,v)$, set
\begin{equation}\label{law}
       \boxed{\quad X*Y:=(x+y,\ A_yu+B_xv+xy).\quad}
\end{equation}
The symbol $1$ in $A_x$ and $B_x$ is the unit of $E$. Thus $Q$ is a loop
with identity element $(0,0)$.
Indeed $A_x^{-1}=A_{-x}$ and $B_x^{-1}=B_{-x}$, since
$x(1\pm a)x=0$. Thus either division problem determines the unknown
vector first and then the unknown exterior component uniquely.

Every finite subset of $Q$ involves only finitely many basis vectors of $V$.
Let $V_0$ be the finite-dimensional subspace spanned by these basis vectors
together with $a$. Then $V_0\oplus\Lambda V_0$ is closed under the product
and both divisions and hence is a finite subloop of $Q$. Consequently,
$Q$ is locally finite.
Moreover, $Q$ is countably infinite by construction.
Finally, $X*X=(2x,2u+2xu)$, and one more multiplication by $X$ gives $(0,0)$.

\bigskip
\sect{3}{The Moufang identity and nonnormality}
For $Z=(z,w)$, define $D(X,Y,Z)$ by subtraction in the underlying vector space,
\[
       (X*Y)*Z-X*(Y*Z)=(0,D(X,Y,Z)).
\]
Expanding \eqref{law} gives
\begin{equation}\label{defect}
                 D(X,Y,Z)=-yzu+xzv-xyw+axyz.
\end{equation}
Indeed, the coefficients of $u,v,w$ and the constant term are respectively
\begin{align*}
 A_z A_y-A_{y+z}&=zy,& A_z B_x-B_x A_z&=xz,\\
 B_{x+y}-B_xB_y&=-xy,& (A_z-1)xy-(B_x-1)yz&=axyz .
\end{align*}
These identities use $ax=-xa$, $a^2=0$ and $2=-1$ in $\F$.
In particular, the last expression is $2xyza=axyz$.

\topic{Moufang identity}
Substituting $X*Y,Z,X$ in \eqref{defect} gives
\begin{align*}
 D(X*Y,Z,X)
 &=-zx(A_yu+B_xv+xy)+(x+y)xw-(x+y)zu+a(x+y)zx\\
 &=D(X,Y,Z)-xyz(1+a)u=A_xD(X,Y,Z).
\end{align*}
In the last equality, $x(1+a)$ kills all terms in \eqref{defect} containing $x$.
Right multiplication by $X$ multiplies differences $(0,d)$ by $A_x$
in the second coordinate. Consequently,
\[
 ((X*Y)*Z)*X-(X*Y)*(Z*X)
   =((X*Y)*Z)*X-(X*(Y*Z))*X.
\]
This gives precisely $(X*Y)*(Z*X)=(X*(Y*Z))*X$.

\topic{Nucleus}
If $X$ is nuclear, first take $Y=(0,1)$ and $Z=(z,0)$.
Then $xz=0$ for every $z\in V$, so $x=0$. Now take $Y=(y,0)$,
$Z=(z,0)$. We obtain $yzu=0$ for all $y,z$. Choose two distinct
basis vectors outside the finite support of $u$. Multiplying by their
product sends the monomials occurring in $u$ to distinct nonzero
monomials up to sign. Thus $u=0$. Here we use that $V$ is infinite-dimensional.

\topic{Commutant}
The second coordinate of $X*Y-Y*X$ is
\begin{equation}\label{comm}
                  2(yau-xav+xy).
\end{equation}
Thus $c=(a,1)$ commutes with every element. More generally,
$C(Q)=\{(\lambda a,\lambda+ab):\lambda\in\F,\ b\in E\}$.
Taking $y=0$ and $v=1$ forces $xa=0$, so $x=\lambda a$. The remaining
condition $ya(u-\lambda)=0$ for all $y$ forces $a(u-\lambda)=0$ by finite
support. This is equivalent to $u-\lambda\in aE$ by the exterior basis.

\topic{Nonnormality}
Take $P=(e_1,0)$, $R=(e_2,0)$ and $S=(e_3,0)$.
The loop associator $T$ is defined by
\[
                (c*P)*R=(c*(P*R))*T .
\]
By \eqref{defect}, the difference between the two bracketings of $c,P,R$
is $(0,-e_1e_2)$. Writing $s=a+e_1+e_2$, we must therefore have
\[
 T=(0,t),\qquad t=B_s^{-1}(-e_1e_2)=-e_1e_2(1-a).
\]
By \eqref{comm}, $T*S-S*T=(0,2e_3at)\ne(0,0)$ since
$a,e_1,e_2,e_3$ are distinct. Hence $T\notin C(Q)$. By \cite[Lemma~1]{GZ},
the commutant cannot be normal. This proves Theorem~A.\hfill$\square$

\bigskip
\sect{4}{Translations by cubes}
We turn to Theorem~B. Let $Q$ be any Moufang loop. Let $G:=\Mlt(Q)$
denote the \emph{multiplication group} of $Q$,
generated by $L_x(y):=xy$ and $R_x(y):=yx$. Permutations act on the left,
with the rightmost applied first. By diassociativity, any two elements
generate a group, so $L_x^n=L_{x^n}$ and $R_x^n=R_{x^n}$.
Let
\[
        K:=\langle hL_{x^3}h^{-1},\,hR_{x^3}h^{-1}: h\in G,\ x\in Q\rangle
          \ \unlhd\ G .
\]
We will first show that each commutant element induces a translation that
commutes with all translations by cubes. Autotopies then let us extend
this to every conjugate of those translations.

\topic{Autotopies}
A triple $(A,B,h)\in G^3$ is an \emph{autotopy} if $A(x)B(y)=h(xy)$
for all $x,y$. Such triples form a group $H$ under componentwise composition.
Put $M_x=L_xR_x=R_xL_x$. The left and right Moufang identities give
\begin{equation}\label{lifts}
 \mathcal L_x=(M_x,L_x^{-1},L_x),\qquad
 \mathcal R_x=(R_x^{-1},M_x,R_x)\quad\text{in }H.
\end{equation}
The two identities are
\[
  ((xu)x)(x^{-1}v)=x(uv),\qquad (ux^{-1})(x(vx))=(uv)x .
\]
Thus the third projection $H\to G$ is onto. From the definition we get
\begin{equation}\label{conj}
 h L_x h^{-1}=L_{A(x)}L_{A(1)}^{-1},\qquad
 h R_x h^{-1}=R_{B(x)}R_{B(1)}^{-1}.
\end{equation}
To check this, use $hL_x=L_{A(x)}B$ and $hR_x=R_{B(x)}A$. Set $x=1$ to eliminate
$B$ and $A$, respectively. An autotopy in which two components fix $1$
has all three components equal to the same automorphism, by setting one
input at a time equal to $1$.

\begin{lemma}\label{central}
If $c\in C(Q)$ and $F=L_c=R_c$, then $F^3\in Z(G)$ and $F\in C_G(K)$.
\end{lemma}
\begin{proof}
Use the convention $[U,V]=UVU^{-1}V^{-1}$. Fix $r\in Q$ and set
$\alpha=[R_r,F]$. The first and third components of
$[\mathcal R_r,\mathcal L_c]$ are $[R_r^{-1},F^2]$ and $\alpha$.
Both fix $1$ because $\langle r,c\rangle$ is an abelian group. Hence
$\alpha$ is an automorphism and
\[
                  \alpha=[R_r^{-1},F^2].
\]
The permutation $\alpha$ fixes $\langle r,c\rangle$ pointwise. As an
automorphism it therefore commutes with $R_r$ and $F$. Consequently
$[R_r^i,F^j]=\alpha^{ij}$ for all integers $i,j$. Taking $i=-1$ and
$j=2$ gives $\alpha=\alpha^{-2}$, whence
\[
          \alpha^3=1,\qquad [R_r^3,F]=[R_r,F^3]=1.
\] Applying the argument in the opposite loop gives
the same statements with $L_r$. This proves $F^3\in Z(G)$ and shows that
$F$ commutes with every translation by a cube.

For a cube $b$, the Moufang identity gives $L_{cb}=M_c L_b R_c^{-1}
=F L_b$, since $F$ commutes with $L_b$. In particular
$R_r F(b)=(cb)r=F(br)=F R_r(b)$. Thus $[R_r^{-1},F^{-1}]$ fixes $b$.
This commutator equals $\alpha$ because $\alpha$ commutes with both factors.
Since $\alpha$ is an automorphism fixing every cube, it commutes with every
translation by a cube. The same holds for $R_r F R_r^{-1}=\alpha F$
and, by passage to the opposite loop, for $L_r F L_r^{-1}$.

Take any $(A,B,h)\in H$ and set $r=A(1)$. The first component of
$\mathcal R_r(A,B,h)$ fixes $1$, so by \eqref{conj} its third component
$h'=R_rh$ conjugates each left translation to a left translation.
Writing $A'=R_r^{-1}A$ for that first component gives
\[
   R_r h L_{x^3} h^{-1} R_r^{-1}
      =\big(h'L_x(h')^{-1}\big)^3=L_{A'(x)}^3 .
\]
Since $R_r F R_r^{-1}$ commutes with the right side, $F$ commutes with
$hL_{x^3}h^{-1}$. Using $\mathcal L_{B(1)}(A,B,h)$ for right
translations gives the other half. This proves the lemma.
\end{proof}

\bigskip
\sect{5}{A finite $3$-group quotient}
We use two facts about groups and loops. First, a nilpotent group generated
by finitely many elements of order dividing three is a finite $3$-group.
Indeed, each successive factor of its lower central series is generated
by the images of the finitely many simple commutators of the corresponding
weight in the generators. Modulo the next term, those commutators are
multilinear, so all these abelian factors have exponent dividing three.
In particular the assertion applies to a group with finite $3$-group
quotient by its center, since that group is nilpotent.

Second, a finite Moufang loop of exponent dividing three has $3$-power
order \cite[Proposition~2.1]{V}, and its multiplication group is a
$3$-group by the Glauberman--Wright theorem \cite[Theorem~5.2]{DV}.

\begin{lemma}\label{quot}
If the largest quotient of $Q$ of exponent dividing three is finite,
then $G/K$ is a finite $3$-group.
\end{lemma}
\begin{proof}
Write $\ell_x=L_xK$, $r_x=R_xK$ in $P=G/K$ and identify $x,y$ when
$(\ell_x,r_x)=(\ell_y,r_y)$. This is a loop congruence. Indeed,
the identities $L_{xy} R_x=M_x L_y$ and $R_{xy} L_y=M_y R_x$ give
\[
  \ell_{xy}=\ell_x r_x\ell_y r_x^{-1},\qquad
  r_{xy}=\ell_y r_y r_x\ell_y^{-1}.
\]
Inversion respects the identification because $\ell_{x^{-1}}=\ell_x^{-1}$
and $r_{x^{-1}}=r_x^{-1}$. So do both divisions by the inverse property. In the quotient loop $Q_0$, all cubes are trivial.
Thus $Q_0$ is finite by hypothesis. In particular, $P$ is generated by
at most $2|Q_0|$ elements of order dividing three.

Each element of $G$ induces a permutation of $Q_0$. Map $H$ to
$\Mlt(Q_0)^2$ by the induced actions of its first two components, and let
$H_0$ be the kernel. For $(A,B,h)\in H_0$ we have $\ell_{A(x)}=\ell_x$
and $r_{B(x)}=r_x$. In particular, $\ell_{A(1)}=r_{B(1)}=1$.
Reducing \eqref{conj} modulo $K$ therefore gives
\[
   (hK)\ell_x(hK)^{-1}=\ell_x,\qquad (hK)r_x(hK)^{-1}=r_x .
\]
Thus $hK\in Z(P)$. Since $H$ projects onto $G$, the third projection
induces an epimorphism $H/H_0\to P/Z(P)$. Now $H/H_0$ embeds in the finite
$3$-group $\Mlt(Q_0)^2$, so its quotient $P/Z(P)$ is a finite $3$-group.
The first fact above now applies to $P$.
\end{proof}

\topic{The normal closure of a translation}
Let $c\in C(Q)$ and $F=L_c$. In $\bar G=G/Z(G)$, let $U$ be the normal
closure of the image of $F$. By Lemma~\ref{central}, $K$ centralizes every
conjugate of $F$, and $F^3\in Z(G)$. Consequently $U$ is generated by at most
$|P|$ elements of order dividing three, where $P=G/K$ is a finite $3$-group
by Lemma~\ref{quot}. The conjugation action of $G$ on $U$ factors through
$P$. Its image contains the inner automorphism group
$\operatorname{Inn}(U)$, so $U/Z(U)\cong\operatorname{Inn}(U)$ is a finite
$3$-group. Hence $U$ itself is a finite $3$-group by the same group argument.

The semidirect product $U\rtimes P$ is a finite $3$-group and therefore
nilpotent. To see the effect on commutators, write $\bar g=g Z(G)$.
Since $gK$ acts on $U$ by conjugation by $\bar g$, for every $u\in U$
we have
\[
  [(u,1),(1,gK)]=([u,\bar g],1)\qquad\text{in }U\rtimes P .
\]
Consequently, the iterated commutator
\[
        [\ldots[[F,g_1],g_2],\ldots,g_d]
\]
belongs to $Z(G)$ for all $g_i\in G$ once $d$ is at least the nilpotency
class of $U\rtimes P$. One further commutator is trivial. Hence
$F\in Z_{d+1}(G)$.

\bigskip
\sect{6}{The upper central series}
The integer $d$ just obtained can be chosen independently of $c$.
To see this, put $m=|P|$ and let $k$ be the nilpotency class of $P$,
with $k=0$ when $P=1$. Since $U/Z(U)$ is isomorphic to a subgroup
of a quotient of $P$, the class of $U$ is at most $k+1$. The argument
with simple commutators in Section~5 shows that
\[
               |U|\ \leq\ 3^{\,m+m^2+\cdots+m^{k+1}}.
\]
Indeed, at weight $i$ there are at most $m^i$ simple commutators in
our generators, each of order dividing three in the corresponding factor.
The order of $U\rtimes P$ is therefore bounded in terms of $P$ alone.
So is its nilpotency class, as each nontrivial lower central factor
has order at least three. In particular, there is a fixed finite $n$ with
$L_c\in Z_n(G)$ for every $c\in C(Q)$.

\topic{Proof of Theorem B}
To transfer this conclusion to $Q$, let $Z_0(Q)=1$ and define
$Z_{i+1}(Q)/Z_i(Q)=Z(Q/Z_i(Q))$. For any Moufang loop $T$,
\[
           Z(\Mlt(T))=\{L_z:z\in Z(T)\}.
\]
Indeed a central permutation $f$ satisfies $f(x)=f(1)x=xf(1)$, and
$L_{f(1)}$ commutes with every $R_y$, which gives the nucleus condition.
The converse is immediate. The natural epimorphism
$\Mlt(T)\to\Mlt(T/Z(T))$ therefore kills the center. For $j\geq 1$
it sends
\[
            Z_j(\Mlt(T))\quad\text{into}\quad
            Z_{j-1}(\Mlt(T/Z(T))).
\]
This follows by induction on $j$ using commutators with arbitrary
elements of the target group and lifting them through the epimorphism.
Applying the inclusion $n$ times shows that $L_c$ acts trivially on
$Q/Z_n(Q)$. Evaluating at the identity yields $c\in Z_n(Q)$.

If $Z(Q)=1$, every term of the upper central series is trivial.
Thus $C(Q)=1$, in particular whenever $\Nuc(Q)=1$.

Finally, the largest quotient of exponent dividing three is the quotient
by the normal subloop generated by all cubes. If $Q$ is finitely
generated, this quotient is finite by Nagy's theorem
\cite[Lemma~3]{N}. This proves Theorem~B.\hfill$\square$

\medskip
\noindent
The distinction between the two theorems is visible inside the example.
For a finite-dimensional $V_0$ containing $a$, any nonzero exterior form $u$
of top degree in $\Lambda V_0$ gives a nuclear element $(0,u)$ of the finite
subloop by \eqref{defect}. Adjoining two new basis vectors $y,z$ makes
$yzu\ne0$, so this element ceases to be nuclear in the larger subloop.

\makeatletter\let\@mkboth\@gobbletwo\makeatother

\end{document}